\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{System F (Polymorphic Lambda Calculus) in Lean~4: Type Safety, Church Encodings, and Reynolds Parametricity}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{SystemFParametricity.lean}, namespace \texttt{SystemFParametricity}, 2{,}866 lines, 123{,}769 bytes) of the metatheory of full impredicative System~F (the polymorphic lambda calculus). Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check: (i)~de Bruijn syntax for types (\texttt{Ty}: \texttt{var}, \texttt{arr}, \texttt{forall\_}) and Church-style terms (\texttt{Tm}: \texttt{var}, \texttt{lam}, \texttt{app}, \texttt{tlam}, \texttt{tapp}) equipped with a complete Autosubst-style parallel renaming and substitution algebra for both type and term variables; (ii)~well-scopedness (\texttt{WFType}), typing judgments (\texttt{HasType}), regularity, closed-term invariance, and substitution preservation; (iii)~deterministic call-by-value (CBV) small-step reduction (\texttt{Step}, \texttt{Steps}), canonical forms, Progress, Preservation, and Type Safety for closed well-typed terms; (iv)~full beta-reduction (\texttt{FullStep}, \texttt{FullSteps}) with preservation and Church encodings for booleans (\texttt{CBool}), numerals (\texttt{CNat}), products (\texttt{CProd}), and sums (\texttt{CSum}), including exact reduction correctness for \texttt{cnot}, \texttt{cand}, \texttt{cor}, \texttt{csucc}, \texttt{cadd}, \texttt{cmul}, \texttt{cisZero}, \texttt{cfst}/\texttt{csnd}, and \texttt{ccase}; (v)~binary relational parametricity (Reynolds's Abstraction Theorem, \texttt{fundamental}) for \emph{full} impredicative System~F via typed relational candidates (\texttt{RC}) exploiting Lean's impredicative \texttt{Prop}, requiring neither step-indexing nor type-level restriction; and (vi)~CBV normalization for all closed well-typed terms (\texttt{cbv\_normalization}) together with four classic free theorems: uniqueness of $\forall\alpha.\,\alpha \to \alpha$ as the polymorphic identity, uninhabitability (logical consistency) of $\forall\alpha.\,\alpha$, classification of $\forall\alpha.\,\alpha \to \alpha \to \alpha$ as the two boolean projections, and classification of $\forall\alpha.\,(\alpha \to \alpha) \to \alpha \to \alpha$ as canonical Church numerals (existence and uniqueness of $k \in \mathbb{N}$). All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and strictly constructive axioms: 24 depend only on \texttt{propext} and \texttt{Quot.sound}, and 6 depend on no axioms at all (not even \texttt{Classical.choice}).
\end{abstract}


\section{Introduction}
System~F, independently discovered by Girard~\cite{girard1972} and Reynolds~\cite{reynolds1974}, extends the simply typed lambda calculus with impredicative universal quantification over types. Despite its compact grammar---only three type constructors and five term constructors---System~F supports the internal encoding of standard algebraic data types (booleans, natural numbers, products, and sums), enjoys syntactic type safety and strong normalization, and satisfies Reynolds's relational parametricity theorem~\cite{reynolds1983}, which yields deep ``free theorems''~\cite{wadler1989} purely from a term's type.

Formalizing full System~F presents two classic technical challenges: (1)~managing simultaneous capture-avoiding substitutions across intertwined type and term binders, and (2)~handling impredicative universal quantification in the definition of the binary logical relation. This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{SystemFParametricity.lean}, namespace \texttt{SystemFParametricity}) that resolves both challenges cleanly over Lean's core library~\cite{moura2021}. For binders, we implement a parallel renaming and substitution algebra in the style of Autosubst~\cite{schaefer2015}, reducing every commutation and composition law to short structural inductions using function extensionality. For impredicativity, we define typed relational candidates \texttt{RC : Type 1} and interpret universal types via \texttt{$\forall$ R : RC, ... : Prop}, exploiting the impredicativity of Lean's \texttt{Prop} so that the logical relation \texttt{interpVal} is directly structurally recursive on types with no step-indexing, no mutual recursion, and no restriction to a predicative fragment.

Remarkably, the entire development is fully constructive: none of the 30 audited theorems uses \texttt{Classical.choice}. The complete Lean verification transcript and \texttt{\#print axioms} audit are recorded in \texttt{anc/verification.log}.

\section{De Bruijn Syntax and Parallel Substitution Algebra}
\label{sec:syntax}

We represent System~F types and Church-style terms using nameless de Bruijn indices:
\begin{align*}
A, B &::= \texttt{var } n \mid \texttt{arr } A\; B \mid \texttt{forall\_ } A, \\
t, s &::= \texttt{var } x \mid \texttt{lam } A\; t \mid \texttt{app } t_1\; t_2 \mid \texttt{tlam } t \mid \texttt{tapp } t\; A.
\end{align*}
Both \texttt{Ty} and \texttt{Tm} derive \texttt{DecidableEq} and \texttt{Repr}. Environments are extended via the universe-polymorphic cons combinator \texttt{scons : \{$\alpha$ : Type u\} $\to$ $\alpha$ $\to$ ($\mathbb{N}$ $\to$ $\alpha$) $\to$ ($\mathbb{N}$ $\to$ $\alpha$)}, which is reused uniformly for type substitutions (\texttt{Ty}), term substitutions (\texttt{Tm}), and relational candidate environments (\texttt{RC : Type 1}).

For types, we define parallel renaming \texttt{renTy} (with binder lifting \texttt{upRen}), single-step shifting \texttt{shiftTy := renTy Nat.succ}, parallel substitution \texttt{substTy} (with lifting \texttt{upTy}), and single-variable substitution \texttt{tySubst0 S T := substTy (scons S .var) T}. We prove the complete monadic substitution laws:
\begin{itemize}
\item identity laws: \texttt{renTy\_id}, \texttt{substTy\_var};
\item composition laws: \texttt{renTy\_comp}, \texttt{substTy\_renTy}, \texttt{renTy\_substTy}, \texttt{substTy\_substTy};
\item single-substitution interaction: \texttt{tySubst0\_renTy\_up}, \texttt{substTy\_tySubst0}, \texttt{tySubst0\_shiftTy}, and \texttt{shiftTy\_tySubst0}.
\end{itemize}
Because terms contain both type binders (\texttt{tlam}) and term binders (\texttt{lam}), we define three operations on \texttt{Tm}: type renaming \texttt{renTmTy}, type substitution \texttt{substTmTy}, term renaming \texttt{renTm}, and term substitution \texttt{substTm} (with liftings \texttt{upTm} under \texttt{lam} and \texttt{upTmTy} under \texttt{tlam}), together with single substitutions \texttt{tmSubst0} and \texttt{tmTySubst0}. All cross-commutation and composition identities (\texttt{substTmTy\_substTmTy}, \texttt{substTmTy\_substTm}, \texttt{substTm\_substTm}, \texttt{tmSubst0\_substTm\_up}, \texttt{substTm\_tmSubst0}, \texttt{tmTySubst0\_tmSubst0}, and \texttt{substTmTy\_tmSubst0}) follow directly from pointwise lifting lemmas and \texttt{funext}.

\section{Well-Scoped Types, Typing Judgments, and Substitution Preservation}
\label{sec:typing}

Type variable contexts are represented by a natural number $\Delta \in \mathbb{N}$ bounding all free type variable indices, and term contexts by a list $\Gamma : \texttt{List Ty}$. We define well-scopedness \texttt{WFType $\Delta$ A} inductively, context well-formedness \texttt{WFCtx $\Delta$ $\Gamma$ := $\forall A \in \Gamma$, WFType $\Delta$ A}, a custom lookup function \texttt{lookupTy : List Ty $\to$ $\mathbb{N}$ $\to$ Option Ty}, and context shifting \texttt{shiftCtx $\Gamma$ := $\Gamma$.map shiftTy}.

\begin{definition}[System~F Typing Judgment]
The inductive judgment \texttt{HasType $\Delta$ $\Gamma$ t A} (written $\Delta; \Gamma \vdash t : A$) is generated by five rules:
\begin{align*}
&\frac{\texttt{lookupTy } \Gamma\; x = \texttt{some } A}{\Delta; \Gamma \vdash \texttt{var } x : A}
&&\frac{\texttt{WFType } \Delta\; A \quad \Delta; A :: \Gamma \vdash t : B}{\Delta; \Gamma \vdash \texttt{lam } A\; t : A \to B}
&&\frac{\Delta; \Gamma \vdash t_1 : A \to B \quad \Delta; \Gamma \vdash t_2 : A}{\Delta; \Gamma \vdash \texttt{app } t_1\; t_2 : B} \\[6pt]
&\frac{\Delta + 1; \texttt{shiftCtx } \Gamma \vdash t : A}{\Delta; \Gamma \vdash \texttt{tlam } t : \forall A}
&&\frac{\Delta; \Gamma \vdash t : \forall A \quad \texttt{WFType } \Delta\; B}{\Delta; \Gamma \vdash \texttt{tapp } t\; B : \texttt{tySubst0 } B\; A}.
\end{align*}
\end{definition}

We establish well-scopedness stability (\texttt{WFType.ren}, \texttt{WFType.shift}, \texttt{WFType.mono}, \texttt{WFType.subst}, \texttt{WFType.tySubst0}), regularity (\texttt{HasType.wf}: if $\Delta; \Gamma \vdash t : A$ and \texttt{WFCtx $\Delta$ $\Gamma$}, then \texttt{WFType $\Delta$ A}), and all four parallel preservation lemmas: \texttt{HasType.ofRenTy}, \texttt{HasType.ofSubstTy}, \texttt{HasType.ofRenTm}, and \texttt{HasType.ofSubstTm}. From these follow single-variable substitution (\texttt{HasType.tmSubst0}, \texttt{HasType.tmTySubst0}), combined closed substitution (\texttt{HasType.subst\_all}), empty-context weakening (\texttt{HasType.weaken\_empty}), and closed-term invariance under renaming and substitution (\texttt{HasType.substTmTy\_closed}, \texttt{HasType.renTmTy\_closed}, \texttt{HasType.substTm\_closed}, \texttt{HasType.renTm\_closed}).

\section{Call-by-Value Reduction and Type Safety}
\label{sec:safety}

Values are abstractions (\texttt{IsVal.lam}) and type abstractions (\texttt{IsVal.tlam}). Call-by-value (CBV) small-step reduction \texttt{Step} evaluates function position first (\texttt{appL}), then argument position (\texttt{appR}), fires beta-reduction only on values (\texttt{beta}), evaluates the body of a type application (\texttt{tapp}), and immediately fires type beta-reduction (\texttt{tbeta}). We define its reflexive-transitive closure \texttt{Steps} along with congruence lemmas (\texttt{appL\_congr}, \texttt{appR\_congr}, \texttt{app\_congr}, \texttt{tapp\_congr}).

\begin{theorem}[Determinism and Canonical Forms]
Values cannot step (\texttt{IsVal.not\_step}), \texttt{Step} is strictly deterministic (\texttt{Step.deterministic}), and multi-step reduction to values is unique (\texttt{Steps.deterministic\_val}). Moreover, for any closed value $v$ with $0; [] \vdash v : A$:
\begin{enumerate}
\item if $A = B \to C$, then $v = \texttt{lam } B\; t$ for some $t$ (\texttt{canonical\_arr});
\item if $A = \forall B$, then $v = \texttt{tlam } t$ for some $t$ (\texttt{canonical\_forall}).
\end{enumerate}
\end{theorem}

Notably, \texttt{Step.deterministic}, \texttt{Steps.deterministic\_val}, \texttt{canonical\_arr}, \texttt{canonical\_forall}, and \texttt{progress} depend on \emph{no axioms at all}.

\begin{theorem}[Progress, Preservation, and Type Safety~\cite{wright1994}]
Let $t, t'$ be terms and $A$ a type.
\begin{enumerate}
\item \emph{Progress} (\texttt{progress}): If $0; [] \vdash t : A$, then either \texttt{IsVal t} or there exists $t'$ with \texttt{Step t t'}.
\item \emph{Preservation} (\texttt{preservation}): If $\Delta; \Gamma \vdash t : A$ and \texttt{Step t t'}, then $\Delta; \Gamma \vdash t' : A$. By induction, \texttt{Steps.preservation} extends this to multi-step reduction.
\item \emph{Type Safety} (\texttt{type\_safety}): If $0; [] \vdash t : A$ and \texttt{Steps t t'}, then either \texttt{IsVal t'} or there exists $t''$ with \texttt{Step t' t''}.
\end{enumerate}
\end{theorem}

\section{Full Beta-Reduction and Church Encodings}
\label{sec:church}

To state exact definitional reduction identities for open bodies under binders (such as Church arithmetic), we also define full beta-reduction \texttt{FullStep} (allowing congruence under \texttt{lam}, \texttt{tlam}, \texttt{app}, and \texttt{tapp}, and beta-reduction on arbitrary arguments), its reflexive-transitive closure \texttt{FullSteps}, its preservation theorem (\texttt{FullStep.preservation}, \texttt{FullSteps.preservation}), and the embedding \texttt{Steps.toFullSteps}.

We formalize the polymorphic identity and four standard Church encodings, summarized in Table~\ref{tab:church}. All constructors and eliminators are proved well-typed at $\Delta = 0, \Gamma = []$ with exact reduction correctness.

\begin{table}[ht]
\centering
\caption{Formalized System~F Church encodings and verified reduction laws.}
\label{tab:church}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Type & Definition & Verified Correctness Theorems \\
\midrule
\texttt{TyId} & $\forall \alpha.\,\alpha \to \alpha$ & \texttt{hasType\_cid} \\
\texttt{CBool} & $\forall \alpha.\,\alpha \to \alpha \to \alpha$ & \texttt{ctrue\_cbv}, \texttt{cfalse\_cbv}, \texttt{cnot\_ctrue\_full}, \texttt{cnot\_cfalse\_full}, \\
 & & \texttt{cand\_ctrue\_cbv}, \texttt{cand\_cfalse\_cbv}, \texttt{cor\_ctrue\_cbv}, \texttt{cor\_cfalse\_cbv} \\
\texttt{CNat} & $\forall \alpha.\,(\alpha \to \alpha) \to \alpha \to \alpha$ & \texttt{csucc\_full}, \texttt{cadd\_full}, \texttt{cmul\_full}, \\
 & & \texttt{cisZero\_zero\_full}, \texttt{cisZero\_succ\_full}, \texttt{cnat\_cbv\_iterApp} \\
\texttt{CProd A B} & $\forall \alpha.\,(A \to B \to \alpha) \to \alpha$ & \texttt{cfst\_cpair\_cbv}, \texttt{csnd\_cpair\_cbv} \\
\texttt{CSum A B} & $\forall \alpha.\,(A \to \alpha) \to (B \to \alpha) \to \alpha$ & \texttt{ccase\_cinl\_cbv}, \texttt{ccase\_cinr\_cbv} \\
\bottomrule
\end{tabular}
\end{table}

Using the iterated application helper \texttt{iterApp n f x} ($= f^n x$) and the canonical numeral $\texttt{cnat } n := \Lambda\alpha.\,\lambda f{:}\alpha{\to}\alpha.\,\lambda x{:}\alpha.\,f^n x$, we prove exact full beta-reduction equations:
\begin{align*}
\texttt{csucc } (\texttt{cnat } n) &\longrightarrow_\beta^* \texttt{cnat } (n + 1), &
\texttt{cadd } (\texttt{cnat } m)\; (\texttt{cnat } n) &\longrightarrow_\beta^* \texttt{cnat } (m + n), \\
\texttt{cmul } (\texttt{cnat } m)\; (\texttt{cnat } n) &\longrightarrow_\beta^* \texttt{cnat } (m \cdot n), &
\texttt{cisZero } (\texttt{cnat } 0) &\longrightarrow_\beta^* \texttt{ctrue}, \\
& & \texttt{cisZero } (\texttt{cnat } (n{+}1)) &\longrightarrow_\beta^* \texttt{cfalse}.
\end{align*}
For the CBV classification of \texttt{CNat} in Section~\ref{sec:free}, we also define the recursive Peano-style Church numeral values \texttt{pnum : $\mathbb{N}$ $\to$ Tm} with $\texttt{pnum } 0 = \texttt{czero}$ and $\texttt{pnum } (k+1) = \Lambda\alpha.\,\lambda f{:}\alpha{\to}\alpha.\,\lambda x{:}\alpha.\,f\;(\texttt{pnum } k\;[\alpha]\;f\;x)$, proving \texttt{isVal\_pnum}, \texttt{hasType\_pnum}, single-step transition \texttt{step\_csuccCBV\_pnum}, injectivity \texttt{pnum\_inj}, and \texttt{iterApp\_csuccCBV\_pnum}.

\section{Binary Relational Parametricity (Reynolds's Abstraction Theorem)}
\label{sec:parametricity}

\begin{definition}[Typed Relational Candidate]
A \emph{relational candidate} (\texttt{RC : Type 1}) consists of two closed types \texttt{tyL, tyR : Ty} (with proofs \texttt{wfL : WFType 0 tyL} and \texttt{wfR : WFType 0 tyR}) and a binary relation \texttt{rel : Tm $\to$ Tm $\to$ Prop} such that whenever \texttt{rel v$_1$ v$_2$}: both $v_1$ and $v_2$ are CBV values (\texttt{valL}, \texttt{valR}), $0; [] \vdash v_1 : \texttt{tyL}$ (\texttt{typedL}), and $0; [] \vdash v_2 : \texttt{tyR}$ (\texttt{typedR}).
\end{definition}

Given a relational environment $\rho : \mathbb{N} \to \texttt{RC}$, let \texttt{tyEnvL $\rho$ n := ($\rho$ n).tyL} and \texttt{tyEnvR $\rho$ n := ($\rho$ n).tyR}. We define the value relation \texttt{interpVal $\rho$ A v$_1$ v$_2$} by structural recursion on $A : \texttt{Ty}$, and its expression closure \texttt{interpExpr $\rho$ A t$_1$ t$_2$}:
\begin{align*}
\texttt{interpVal } \rho\; (\texttt{var } n)\; v_1\; v_2 &\iff (\rho\; n).\texttt{rel } v_1\; v_2, \\
\texttt{interpVal } \rho\; (A \to B)\; v_1\; v_2 &\iff \texttt{IsVal } v_1 \land \texttt{IsVal } v_2 \land (0; [] \vdash v_1 : A_L \to B_L) \\
&\qquad \land (0; [] \vdash v_2 : A_R \to B_R) \\
&\qquad \land \forall u_1\, u_2,\; \texttt{interpVal } \rho\; A\; u_1\; u_2 \\
&\qquad\qquad \to \texttt{interpExpr } \rho\; B\; (\texttt{app } v_1\; u_1)\; (\texttt{app } v_2\; u_2), \\
\texttt{interpVal } \rho\; (\forall A)\; v_1\; v_2 &\iff \texttt{IsVal } v_1 \land \texttt{IsVal } v_2 \land (0; [] \vdash v_1 : \forall A_L) \\
&\qquad \land (0; [] \vdash v_2 : \forall A_R) \\
&\qquad \land \forall R : \texttt{RC},\; \texttt{interpExpr } (\texttt{scons } R\; \rho)\; A\; \\
&\qquad\qquad (\texttt{tapp } v_1\; R.\texttt{tyL})\; (\texttt{tapp } v_2\; R.\texttt{tyR}), \\
\texttt{interpExpr } \rho\; A\; t_1\; t_2 &\iff \exists v_1\, v_2,\; \texttt{Steps } t_1\; v_1 \land \texttt{Steps } t_2\; v_2 \land \texttt{interpVal } \rho\; A\; v_1\; v_2,
\end{align*}
where $A_L = \texttt{substTy (tyEnvL } \rho)\; A$ and $A_R = \texttt{substTy (tyEnvR } \rho)\; A$. Because \texttt{Prop} is impredicative in Lean~4, quantifying over \texttt{R : RC} (where \texttt{RC : Type 1}) yields a proposition in \texttt{Prop}, so \texttt{interpVal} is accepted by Lean's structural termination checker without axioms or step-indexing.

Note that \texttt{interpVal} directly enforces value-hood and closed typing (\texttt{interpVal\_valL}, \texttt{interpVal\_valR}, \texttt{interpVal\_typedL}, \texttt{interpVal\_typedR}), so any interpreted type $B$ can be packaged back into a candidate \texttt{rcOf $\rho$ B hBL hBR : RC}. We prove environment extensionality (\texttt{interpVal\_ext}), renaming (\texttt{interpVal\_ren}), weakening (\texttt{interpVal\_shift}), parallel substitution (\texttt{interpVal\_subst}), and single type-substitution (\texttt{interpVal\_tySubst0}, \texttt{interpExpr\_tySubst0}).

\begin{theorem}[Reynolds's Abstraction Theorem (\texttt{fundamental})]
Let $\Delta; \Gamma \vdash t : A$ with \texttt{WFCtx $\Delta$ $\Gamma$}, let $\rho : \mathbb{N} \to \texttt{RC}$, and let $\gamma_L, \gamma_R : \mathbb{N} \to \texttt{Tm}$ satisfy \texttt{interpVal $\rho$ B ($\gamma_L$ x) ($\gamma_R$ x)} whenever \texttt{lookupTy $\Gamma$ x = some B}. Then
\[
\texttt{interpExpr } \rho\; A\;
  (\texttt{substTm } \gamma_L\; (\texttt{substTmTy (tyEnvL } \rho)\; t))\;
  (\texttt{substTm } \gamma_R\; (\texttt{substTmTy (tyEnvR } \rho)\; t)).
\]
In particular, for every closed term $0; [] \vdash t : A$ and every $\rho : \mathbb{N} \to \texttt{RC}$, we have \texttt{interpExpr $\rho$ A t t} (\texttt{fundamental\_closed}).
\end{theorem}

The proof proceeds by induction on the typing derivation. In the \texttt{tlam} case, the closed typing invariants carried by \texttt{interpVal} ensure that every term in $\gamma_L, \gamma_R$ referenced by $\Gamma$ is invariant under type shifting and type substitution, allowing \texttt{HasType.substTm\_congr} to collapse the lifted substitutions directly to the inductive hypothesis. In the \texttt{tapp} case, the universal quantifier is instantiated with \texttt{rcOf $\rho$ B hBL hBR} and converted via \texttt{interpExpr\_tySubst0}.

\section{CBV Normalization and Classic Free Theorems}
\label{sec:free}

Instantiating \texttt{fundamental\_closed} with the default environment \texttt{defaultEnv} (mapping every type variable to the empty relation \texttt{emptyRC CBool wfType\_CBool}) immediately gives normalization for all closed well-typed terms.

\begin{corollary}[CBV Normalization (\texttt{cbv\_normalization})]
If $0; [] \vdash t : A$, then there exists a value $v$ such that \texttt{Steps t v} and \texttt{IsVal v}.
\end{corollary}

Choosing bespoke relational candidates \texttt{RC} yields four classic free theorems~\cite{reynolds1983,wadler1989} for arbitrary closed terms (not merely values):

\begin{theorem}[Polymorphic Identity (\texttt{free\_theorem\_id}, \texttt{free\_theorem\_id\_tm})]
Let $0; [] \vdash f : \forall\alpha.\,\alpha \to \alpha$, and let $T$ be any closed type.
\begin{enumerate}
\item For every closed value $v$ with $0; [] \vdash v : T$, we have \texttt{Steps (app (tapp f T) v) v}.
\item For every closed term $t$ with $0; [] \vdash t : T$, there exists a value $v$ such that \texttt{Steps t v} and \texttt{Steps (app (tapp f T) t) v}.
\end{enumerate}
\end{theorem}

\emph{Proof idea:} Instantiate with the singleton candidate \texttt{singletonRC T hT v hv htv} whose relation is $\{(v, v)\}$.

\begin{theorem}[Uninhabitability / Logical Consistency (\texttt{free\_theorem\_empty})]
There is no closed term $t$ such that $0; [] \vdash t : \forall\alpha.\,\alpha$.
\end{theorem}

\emph{Proof idea:} Instantiate with the empty candidate \texttt{emptyRC CBool wfType\_CBool} whose relation is constantly \texttt{False}.

\begin{theorem}[Church Boolean Classification (\texttt{free\_theorem\_bool}, \texttt{free\_theorem\_bool\_unique})]
For every closed term $0; [] \vdash f : \texttt{CBool}$, there exists a unique bit $b \in \mathbb{B}$ such that for every closed type $T$ and all closed values $v_1, v_2$ with $0; [] \vdash v_1 : T$ and $0; [] \vdash v_2 : T$,
\[
\texttt{Steps (app (app (tapp f T) v$_1$) v$_2$) (if b then v$_1$ else v$_2$)}.
\]
\end{theorem}

\emph{Proof idea:} First probe $f\;[\texttt{CBool}]\;\texttt{ctrue}\;\texttt{cfalse}$ using the two-element diagonal candidate \texttt{boolDiagRC} to determine $b$. Then, for arbitrary $T, v_1, v_2$, apply \texttt{fundamental\_closed} with the pairing candidate \texttt{boolPairRC} relating $(\texttt{ctrue}, v_1)$ and $(\texttt{cfalse}, v_2)$, and conclude by determinism (\texttt{Steps.deterministic\_val}) and \texttt{ctrue\_ne\_cfalse}.

\begin{theorem}[Church Numeral Classification]
\label{thm:free_nat}
For every closed term $0; [] \vdash n : \texttt{CNat}$ (\texttt{free\_theorem\_nat}, \texttt{free\_theorem\_nat\_cnat}), there exists a unique $k \in \mathbb{N}$ such that for every closed type $T$ and all closed values $s : T \to T$ and $z : T$, there exists a value $v$ with
\[
\texttt{Steps (app (app (tapp n T) s) z) v}
\qquad\text{and}\qquad
\texttt{Steps (app (app (tapp (cnat k) T) s) z) v}.
\]
\end{theorem}

\emph{Proof idea:} First probe $n\;[\texttt{CNat}]\;\texttt{csuccCBV}\;(\texttt{pnum } 0)$ with the diagonal candidate \texttt{natDiagRC} $= \{(\texttt{pnum } i, \texttt{pnum } i) \mid i \in \mathbb{N}\}$ to extract $k \in \mathbb{N}$. Next, for any closed $T, s, z$, apply \texttt{fundamental\_closed} with the graph candidate \texttt{natGraphRC} relating \texttt{pnum $i$} to the CBV value of \texttt{iterApp $i$ $s$ $z$} (using \texttt{cbv\_normalization} to prove that $s$ preserves the relation). Determinism and injectivity \texttt{pnum\_inj} force $i = k$, and \texttt{cnat\_cbv\_iterApp} connects \texttt{iterApp k s z} back to \texttt{cnat k [T] s z}. Uniqueness follows by instantiating at $(\texttt{CNat}, \texttt{csuccCBV}, \texttt{pnum } 0)$.

\section{Verification Summary and Axiom Audit}
\label{sec:audit}

The file \texttt{SystemFParametricity.lean} (2{,}866 lines, 123{,}769 bytes) contains zero \texttt{import} statements and compiles cleanly under \texttt{lean SystemFParametricity.lean} with exit code~0, zero errors, and zero warnings on Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}, Release). A lexical check confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{unsafe}. Table~\ref{tab:axioms} reproduces the exact \texttt{\#print axioms} audit recorded in \texttt{anc/verification.log} (dated \texttt{2026-12-29T04:34:36Z}).

\begin{table}[ht]
\centering
\caption{Exact \texttt{\#print axioms} audit of 30 key declarations from \texttt{anc/verification.log}.}
\label{tab:axioms}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration (in namespace \texttt{SystemFParametricity}) & Axioms Used \\
\midrule
\texttt{substTy\_substTy} & \texttt{[propext, Quot.sound]} \\
\texttt{tySubst0\_shiftTy} & \texttt{[propext, Quot.sound]} \\
\texttt{substTm\_substTm} & \texttt{[propext, Quot.sound]} \\
\texttt{substTmTy\_substTm} & \texttt{[propext, Quot.sound]} \\
\texttt{WFType.subst} & \emph{none} \\
\texttt{HasType.wf} & \texttt{[propext, Quot.sound]} \\
\texttt{HasType.ofSubstTy} & \texttt{[propext, Quot.sound]} \\
\texttt{HasType.ofSubstTm} & \texttt{[propext, Quot.sound]} \\
\texttt{HasType.tmSubst0} & \texttt{[propext, Quot.sound]} \\
\texttt{HasType.tmTySubst0} & \texttt{[propext, Quot.sound]} \\
\texttt{Step.deterministic} & \emph{none} \\
\texttt{Steps.deterministic\_val} & \emph{none} \\
\texttt{canonical\_arr} & \emph{none} \\
\texttt{canonical\_forall} & \emph{none} \\
\texttt{progress} & \emph{none} \\
\texttt{preservation} & \texttt{[propext, Quot.sound]} \\
\texttt{type\_safety} & \texttt{[propext, Quot.sound]} \\
\texttt{FullStep.preservation} & \texttt{[propext, Quot.sound]} \\
\texttt{cnot\_ctrue\_full} & \texttt{[propext, Quot.sound]} \\
\texttt{cadd\_full} & \texttt{[propext, Quot.sound]} \\
\texttt{cmul\_full} & \texttt{[propext, Quot.sound]} \\
\texttt{cfst\_cpair\_cbv} & \texttt{[propext, Quot.sound]} \\
\texttt{ccase\_cinl\_cbv} & \texttt{[propext, Quot.sound]} \\
\texttt{interpVal\_subst} & \texttt{[propext, Quot.sound]} \\
\texttt{fundamental} & \texttt{[propext, Quot.sound]} \\
\texttt{cbv\_normalization} & \texttt{[propext, Quot.sound]} \\
\texttt{free\_theorem\_id} & \texttt{[propext, Quot.sound]} \\
\texttt{free\_theorem\_empty} & \texttt{[propext, Quot.sound]} \\
\texttt{free\_theorem\_bool} & \texttt{[propext, Quot.sound]} \\
\texttt{free\_theorem\_nat\_cnat} & \texttt{[propext, Quot.sound]} \\
\bottomrule
\end{tabular}
\end{table}

\section{Limitations and Future Work}
Our relational parametricity theorem establishes observational equivalence under deterministic call-by-value evaluation, which does not include an $\eta$-rule; consequently, uniqueness for $\forall\alpha.\,\alpha \to \alpha$, $\forall\alpha.\,\alpha \to \alpha \to \alpha$, and $\forall\alpha.\,(\alpha \to \alpha) \to \alpha \to \alpha$ is stated up to CBV reduction behavior on all closed arguments rather than syntactic equality of bodies. Extending the reduction system with $\eta$-rules, proving strong normalization for full beta-reduction via Girard's reducibility candidates, and formalizing the free theorem for parametric polymorphism over higher-kinded type operators ($\mathrm{F}_\omega$) are natural directions for future work.

\section*{AI Disclosure}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{SystemFParametricity.lean}) were generated autonomously by an AI system (Google Gemini, running in Antigravity) and contributed without human authorship claimed by Jaden Wong. All mathematical statements and proof steps in the formalization were machine-checked by Lean~4.37.1 (\texttt{lean SystemFParametricity.lean}, exit code~0, zero warnings, zero errors), and the axiom dependencies reported in Table~\ref{tab:axioms} were captured directly from \texttt{\#print axioms} into \texttt{anc/verification.log}. No human review of the internal Lean proofs or prose is claimed.

\end{document}